\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{gray}{0.08}
\definecolor{mist}{gray}{0.89}
\definecolor{faint}{gray}{0.97}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\tikzset{
  chart/.style={font=\small,>=Stealth,line width=.55pt},
  block/.style={draw=ink,fill=mist,minimum height=7.3mm,align=center,inner sep=3pt},
  probe/.style={draw=black!75,dashed,fill=white,minimum height=7.3mm,align=center,inner sep=3pt},
  plate/.style={draw=black!75,fill=faint,minimum height=7.3mm,align=center,inner sep=3pt},
  flowarrow/.style={->,draw=ink,line width=.75pt},
  mute/.style={font=\small\sffamily,text=black!85}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\ii}{\mathrm i}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}

\DeclareMathOperator{\Real}{Re}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Symmetry Breaking in Three-Term Approximation of Binary Harmonic Tensors}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont
  Symmetry Breaking in Three-Term Approximation\\of Binary Harmonic Tensors}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We approximate a nonzero real binary harmonic tensor
$T_d(c)=\Real(c(e_0+\ii e_1)^{\otimes d})$ by three real products
with unit factors and coefficients bounded by $A|c|$ in magnitude.
For $d\ge18$ and $0<A\le13/10$, restricting the terms to symmetric
powers increases the minimum squared Frobenius error by more than
$A^2|c|^2/100$. Under the same coefficient bound, no optimal
sum is invariant under all permutations of the slots.

Our construction singles out one slot. Conversely, suppose that
after dividing all coefficients by $A|c|$ the weighted products
nearly cancel and the sum of the absolute weights exceeds two
by a fixed margin. Deleting one slot then makes the remaining
unit products nearly parallel up to sign. This leads to a planar
triangle problem. When $A_d/d\to a>0$, the normalized costs for
general products and for powers, multiplied by $d$, have different
limits exactly for $0<a<a_*\approx0.19805$. Whether the first
cap admitting an optimal sum of powers, divided by $d$, tends
to $a_*$ remains open.
For each $0<a<a_*$ and all sufficiently large $d$, no optimal
tensor is symmetric anywhere in $0<A\le ad$.
\end{abstract}

\section{Three terms under a common bound}\label{sec:intro}

A best rank-one approximation to a real symmetric tensor can
always be chosen symmetric \cite[Theorem~9]{friedone}. Can symmetry
persist with several terms whose individual sizes are bounded?
Consider
\[
 T_d(c)=\Real(c(e_0+\ii e_1)^{\otimes d}),\qquad c\in\CC\setminus\{0\},
 \qquad d\ge1,
\]
where $e_0,e_1$ are the coordinate vectors of $\RR^2$.
These are all nonzero real symmetric trace-free tensors on
the plane \cite[Lemma~1.1]{approximation}. With two terms the
answer is positive at every coefficient bound for $d\ge3$
\cite[Theorem~1.1]{symmetry}. With three terms we exhibit a
range of bounds where powers incur a strict loss and no optimal
\emph{sum} is symmetric.

\subsection{What fails at a finite cap}

Fix a cap parameter $A>0$. Take real unit vectors $v_{ji}$ in the
plane and real coefficients $\lambda_j$ with $|\lambda_j|\le A|c|$.
The first index $j$ labels the product and the second $i$ the slot.
Put
\[
 P_j=\bigotimes_{i=1}^d v_{ji},\qquad Y=\sum_{j=0}^2\lambda_jP_j .
\]
Write $E_d(A,c)$ for the minimum of $\norm{T_d(c)-Y}_F^2$, where
the Frobenius norm is the Euclidean norm of the entries. For
$E_d^{\rm sym}(A,c)$ require each $P_j$ to be a power $v_j^{\otimes d}$.
The coefficients remain signed, also when $d$ is even. Both minima
exist by compactness.

The restriction in $E_d^{\rm sym}$ applies to each term separately.
Nonsymmetric products could in principle sum to a symmetric tensor.
The second assertion below rules this out at an optimum.

\begin{theorem}[Symmetry breaking]\label{thm:breaking}
For $d\ge18$, $0<A\le13/10$ and $c\ne0$,
\[
 E_d^{\rm sym}(A,c)-E_d(A,c)>A^2|c|^2/100.
\]
No tensor attaining $E_d(A,c)$ is invariant under every
permutation of the slots.
\end{theorem}

The displayed difference divided by $2^{d-1}|c|^2$ gives the gap in
squared relative error, since $\norm{T_d(c)}_F^2=2^{d-1}|c|^2$.
We do not claim that order $18$ is necessary.

\smallhead{Removing the amplitude}
Identify unit vectors with complex numbers of modulus one. Pairing
$T_d(c)$ with a unit product gives $\Real(c\prod_i v_i)$.
Rotating every slot by the same unit complex number $q$ with
$q^d=c/|c|$ and dividing by $|c|$ carries the problem to
$T=T_d(1)$. The rotation commutes with all slot permutations.
In these new coordinates write the approximant as $AZ$ with
\[
 Z=\sum_{j=0}^2 b_jP_j,\qquad |b_j|\le1 .
\]
The products now refer to the rotated factors. Put
\begin{equation}\label{eq:cost}
 \mathcal E_A(Z)
 =\norm Z_F^2+\frac2A(3-\langle T,Z\rangle)
 =\frac{\norm{T-AZ}_F^2-\norm T_F^2+6A}{A^2}.
\end{equation}
Both summands in the middle expression are nonnegative, since
$\langle T,Z\rangle\le\sum_j|b_j|\le3$. Denote the minima of
$\mathcal E_A$ over all products and over powers by $e_d(A)$
and $e_d^{\rm sym}(A)$ respectively. Then
\begin{equation}\label{eq:gap}
 E_d^{\rm sym}(A,c)-E_d(A,c)
 =|c|^2 A^2\big(e_d^{\rm sym}(A)-e_d(A)\big).
\end{equation}

For $d>3$ this normalization relates to the excess in
\cite[(1)]{symmetry} at $k=3$ by
\[
 \frac{E_d(A,c)}{|c|^2}=B_{d,3}+G(A)
 =2^{d-1}-6A+A^2 e_d(A),\qquad B_{d,3}=\sum_{j=3}^{d-1}\binom{d-1}j .
\]
The same identity holds with $E_d,G,e_d$ replaced by their
counterparts for powers.

\subsection{The cost as the order grows}

For bounded positive caps $e_d(A_d)\to0$ by Theorem~\ref{thm:critical}.
For powers the following sufficient condition gives a positive limit.
We do not claim it is necessary.

\begin{theorem}[Bounded caps]\label{thm:bounded}
Set $m_\infty=3-3\cdot2^{-1/3}$. Suppose $A_d>0$ eventually. Then
\[
 \limsup_{d\to\infty} A_d\sqrt{m_\infty}\le1
 \quad\Longrightarrow\quad e_d^{\rm sym}(A_d)\longrightarrow m_\infty.
\]
In particular, $A_d\le1/\sqrt{m_\infty}$ eventually suffices, where
$5/4<1/\sqrt{m_\infty}<13/10$.
\end{theorem}

For caps proportional to $d$, a triangle in the complex plane
describes the leading cost for general products. Take
$x,y\in\mathbb C$ and $u,v\in\mathbb R$ with
$|x|,|y|,|x+y|\le1$. The three vectors are $x,y,-x-y$ and the three
angles are $u,v,0$. Define
\begin{equation}\label{eq:trial}
  \begin{gathered}
  V=|ux+vy|,\qquad
  S=|x e^{\mathrm i u}+y e^{\mathrm i v}-(x+y)|,\\
  H(a)=\inf_{x,y,u,v}\left(V^2+\frac2a(3-S)\right)
  \quad (a>0).
  \end{gathered}
\end{equation}
The zero angle fixes a common shift. Since the three vectors sum to
zero, adding the same number to all three angles preserves both
$V$ and $S$. The first moment $V$ measures the cost of spreading the
angles over many slots. The sum $S$ measures the correlation attainable
after a common rotation.

\begin{theorem}[Leading costs and critical ratio]\label{thm:critical}
Let $A_d>0$. If $A_d/d\to0$, then
$d\,e_d(A_d)\to 4\pi^2/3$. If $A_d/d\to a\in(0,\infty)$, then
\[
 d\,e_d(A_d)\longrightarrow H(a),\qquad
 d\,e_d^{\mathrm{sym}}(A_d)\longrightarrow 2/a.
\]
We have $H(a)<2/a$ for $0<a<a_*$ and $H(a)=2/a$
for $a\ge a_*$, where
\begin{equation}\label{eq:critical}
 \begin{gathered}
 a_* = \max_{\pi/3\le t\le 2\pi/3}
        \frac{2(\sqrt3\sin t-1-\cos t)}{3t^2},\\
 0.19805009405654215 < a_* < 0.19805009405654216 .
 \end{gathered}
\end{equation}
\end{theorem}

Equality of leading costs need not by itself give an exact power
minimizer. To discuss exact equality define, for $d\ge18$,
\begin{equation}\label{eq:first}
 A_{\rm first}(d)=\inf\{A>0:e_d(A)=e_d^{\rm sym}(A)\}.
\end{equation}
The two minima coincide for all sufficiently large caps at each
fixed order $d>3$ by \cite[Theorem~1.2]{symmetry}. That result
fixes $d$ and lets $A$ grow. Here we also let $d$ grow and ask
how the answer depends on $A/d$.

\begin{corollary}[First return of a power minimizer]\label{cor:return}
For $d\ge18$ the infimum in \eqref{eq:first} is attained and
$A_{\rm first}(d)>13/10$. For each $0<a<a_*$, all sufficiently
large orders satisfy $A_{\rm first}(d)>ad$. Throughout $0<A\le ad$
at these orders and for every $c\ne0$, all optimal tensors are
nonsymmetric.
\end{corollary}

We leave open the behavior of the exact equality set beyond
its first point and whether $A_{\rm first}(d)/d$ tends to $a_*$.

\subsection{Related results and proof outline}

The two-term reduction of \cite[Section~2]{symmetry} compares
all products with powers under a coefficient bound. Eisenmann
and Uschmajew \cite[Proposition~3.1]{eu} compare Frobenius and
spectral norms under symmetrization for rank-two tensors.
Under orthogonality constraints, Mickelin and Karaman
\cite[Theorem~4.13]{mk} already exhibit a symmetric target
with no symmetric optimal rank-two approximation. The products
here need satisfy no mutual orthogonality. Phan, Tichavsk\'y and
Cichocki \cite[(3), (4) and (36)]{phan} consider a sum of squared
coefficients in low-rank approximation. We impose three separate
bounds, one per coefficient.

For these targets, removing the cap when $d>3$ gives an unattained
infimum with three products \cite[Theorem~1.2]{approximation}.
Symmetric nearest tensors do exist in the real border rank
closure \cite[Theorem~3.1]{approximation}. The constrained
problem has an optimum at each cap.
Sections~\ref{sec:witness} and~\ref{sec:obstruction} separate powers
from general products. Section~\ref{sec:output} rules out symmetric
optimal tensors. The lower bound for powers also gives
Theorem~\ref{thm:bounded} in
Section~\ref{sec:bounded}.

For the asymptotic comparison, Section~\ref{sec:slot} locates
one exceptional slot. Sections~\ref{sec:limit} and~\ref{sec:critical}
reduce the problem for general products to \eqref{eq:trial} and find
the critical ratio. Section~\ref{sec:return} completes the
comparison and makes the strict inequality uniform down to
arbitrarily small positive caps.

\section{One large angle and many small ones}\label{sec:witness}

Let $d=n+1$, $n\ge1$, and $u(x)=(\cos x,\sin x)$. Set
\[
 P(x)=u(x)\otimes u(-x/n)^{\otimes n}.
\]
The sum of the angles is zero. Thus $\langle T,P(x)\rangle=1$
for every $x$, and the second summand of \eqref{eq:cost} vanishes
for $Z=P(0)+P(x)+P(-x)$. The first slot can carry a large angle
while the other $n$ slots share the correction
(Figure~\ref{fig:witness}). Taking inner products gives
\begin{equation}\label{eq:ray}
 e_d(A)\le 3+4\cos x\,\cos^n(x/n)+2\cos(2x)\cos^n(2x/n).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
 \foreach \p/\tit in {0/{first slot},7.6/{each of the other $n$ slots}}{
  \begin{scope}[xshift=\p cm]
   \node[mute] at (0,2.04) {\tit};
   \draw[black!40] (0,0) circle[radius=1.43cm];
   \draw[flowarrow] (0,0)--(1.43,0) node[right] {$0$};
  \end{scope}
 }
 \draw[flowarrow] (0,0)--(135:1.43) node[left] {$x$};
 \draw[flowarrow,dashed] (0,0)--(-135:1.43) node[left] {$-x$};
 \draw[flowarrow] (7.6,0)--++(-22:1.43) node[right] {$-x/n$};
 \draw[flowarrow,dashed] (7.6,0)--++(22:1.43) node[right] {$x/n$};
 \node at (3.8,.35) {$x+n(-x/n)=0$};
 \node at (3.8,-.35) {$-x+n(x/n)=0$};
\end{tikzpicture}
\caption{Three directions in each slot for $d\ge18$ and $x=3\pi/4$.
The sloping directions on the left are perpendicular. The small angles
on the right are exaggerated. Match the horizontal, solid sloping and
dashed arrows across slots. Each product has unit correlation with the target.}
\label{fig:witness}
\end{figure}

For $x=3\pi/4$, the last summand in \eqref{eq:ray} is zero.
We claim that for every $A>0$,
\begin{equation}\label{eq:witness}
 e_d(A)\le 3-2\sqrt2\,\cos^n(3\pi/(4n))<599/1000
 \qquad(d\ge18).
\end{equation}
To include $d=18$, we treat $n=17,18$ separately. Write $z_n=3(3.1416)/(4n)$ and
$\tau=(12005/10000)/(141421/100000)$. We use
$\pi<3.1416$, $\sqrt2>141421/100000$ and $\cos y\ge1-y^2/2$.
For $n\ge19$, Bernoulli's inequality gives
\[
 \cos^n(3\pi/(4n))\ge(1-z_n^2/2)^n
 \ge1-n z_n^2/2\ge1-19 z_{19}^2/2>\tau .
\]
For $n=18$, direct substitution gives $(1-z_{18}^2/2)^{18}>\tau$.
For $n=17$ start with $p=1-(z_{17}/4)^2/2$ and apply the
double-angle formula twice. Both $p$ and $2p^2-1$ are positive,
and
\[
 \cos^{17}(3\pi/68)\ge\big(2(2p^2-1)^2-1\big)^{17}>\tau .
\]
The last comparisons follow by clearing positive denominators.
This proves \eqref{eq:witness}.

\section{Why three powers cost more}\label{sec:obstruction}

We first impose full magnitude on each of the three coefficients.
Define
\begin{equation}\label{eq:mean}
 m_d=\min_{0\le h\le1} R_d(h),\qquad
 R_d(h)=3-4\left(\frac{1+h}{2}\right)^{d/2}+2h^d.
\end{equation}
This is a continuous minimum, and $m_d\le1$ by taking $h=1$.

\begin{lemma}[Three signed powers]\label{lem:angles}
For $d\ge2$ and $V_j=\pm v_j^{\otimes d}$ with $\norm{v_j}=1$,
\[
 \norm{V_0+V_1+V_2}_F^2\ge m_d .
\]
The sequence $m_d$ is nondecreasing, with $m_{18}>60915/100000$.
\end{lemma}
\begin{proof}
Let $a,b,c'$ be the three pairwise inner products of the
vectors, and $p,q,r$ the corresponding inner products of the
signed powers. The determinant of their planar vector Gram
matrix vanishes, and the power signs cancel in the product.
\[
 a^2+b^2+(c')^2=1+2abc',\qquad pqr=(abc')^d.
\]
If $p,q,r$ are all negative, $abc'<0$, so
$|p|+|q|+|r|\le a^2+b^2+(c')^2\le1$ and the squared norm
is at least one.

Otherwise relabel so $r\ge0$ and write
$|a|=\cos\alpha$, $|b|=\cos\beta$ with
$\alpha,\beta\in[0,\pi/2]$. The squared norm is at least
$3-2|a|^d-2|b|^d+2|c'|^d$. If $\alpha+\beta\ge\pi/2$,
then $\cos^d\alpha+\cos^d\beta\le1$ and we are done.
If $\alpha+\beta\le\pi/2$, the Gram equation gives
$|ab-c'|=\sin\alpha\sin\beta$. Consequently
$|c'|\ge\cos(\alpha+\beta)$, and a lower bound is
\[
 F(\alpha,\beta)
 =3-2\cos^d\alpha-2\cos^d\beta+2\cos^d(\alpha+\beta).
\]
On the boundary of the closed triangle this function is at
least one. At an interior minimum,
\[
 g(\alpha)=g(\beta)=g(\alpha+\beta),\qquad
 g(x)=\sin x\cos^{d-1}x .
\]
On $(0,\pi/2)$ the derivative of $g$ has the sign of
$1-d\sin^2 x$, so it vanishes at most once. Rolle's theorem
excludes three distinct arguments. Hence $\alpha=\beta$.
Here $F(\alpha,\alpha)=R_d(\cos(2\alpha))$, proving the bound.

For $1\le n\le d$, convexity with exponent $s=d/n$ gives
$((1+h)/2)^s\le(1+h^s)/2$. Thus
$R_d(h)\ge R_n(h^s)\ge m_n$. For $d=18$ the endpoint values
exceed $60915/100000$. Any interior minimum satisfies
\[
 2h^{17}=((1+h)/2)^8,\qquad
 2h^9\left(\frac{2h}{1+h}\right)^8=1 .
\]
The function on the left of the second equation increases with $h$.
Substitution bounds
a solution between $\ell=948283/10^6$ and $r_0=948284/10^6$.
Consequently $R_{18}(h)\ge3-4((1+r_0)/2)^9+2\ell^{18}
>60915/100000$ at such a minimum.
\end{proof}

\smallhead{Allowing shorter coefficients}
Let $Z$ be any feasible sum of three powers and put
$L=\sum_j(1-|b_j|)$. Increasing each magnitude to one, with
either sign at zero, changes the norm by at most $L$. Thus
$\norm Z_F+L\ge\sqrt{m_d}$. Also $3-\langle T,Z\rangle\ge L$.
For every $s\ge0$ with $As\le1$, use
$\norm Z_F^2\ge2s\norm Z_F-s^2$ to obtain
\begin{equation}\label{eq:penalty}
 e_d^{\rm sym}(A)\ge2s\sqrt{m_d}-s^2
 \qquad(d\ge2).
\end{equation}
For $d\ge18$, Lemma~\ref{lem:angles} gives
$\sqrt{m_d}>78048/100000$. Taking $s=10/13$ for $0<A\le13/10$
gives $e_d^{\rm sym}(A)>609/1000$. Together
with \eqref{eq:witness} and \eqref{eq:gap} this proves the first
claim of Theorem~\ref{thm:breaking}.

\section{Ruling out symmetric outputs}\label{sec:output}

Could nonsymmetric products still give a symmetric optimum?
For three nonzero terms we test symmetry on two slots at a time.

\begin{lemma}\label{lem:power}
Let $d\ge6$ and $Z=\sum_j b_jP_j$ be symmetric, with three
terms and $0<|b_j|\le1$. Either every term is a power up to
sign or
\[
 Z=\lambda u^{\otimes d}+\mu v^{\otimes d},
 \qquad \norm u=\norm v=1,\quad |\mu|\le1 .
\]
\end{lemma}
\begin{proof}
If all terms have a common factor line in one slot, the tensor
is a multiple of a power. Indeed, in a common basis starting
with that direction, any entry using the second direction in
this slot vanishes. Symmetry then gives the same conclusion
in every slot. We may take $\mu=0$.

Suppose next that every pair of terms differs in factor line
in at least four slots. Fix a term and any two slots. Outside
the pair, choose two distinct slots in which to eliminate the
other terms, one per slot. First choose a slot where the first
rival differs from the fixed term. For the second rival there
is still a slot outside the three already reserved. Contract
there against the respective perpendiculars and in all remaining
slots outside the pair against the fixed factors. A nonzero
multiple of the fixed two-factor product survives. It must be
symmetric, so the two factor lines agree. This proves the first
alternative.

In the remaining case two terms have the same factor line
outside a set $B$ of at most three slots. Assume there is no
slot with a line common to all three terms. For any two slots,
there is a slot outside them and $B$, since $d\ge6$. There
one perpendicular kills both terms and preserves the third.
The same two-slot test shows that the third term is a power
up to sign. Subtract it. What remains is symmetric with a
common line in a slot, hence is a multiple of a power. The
subtracted term keeps its original magnitude, giving the
required bound on $|\mu|$.
\end{proof}

\begin{lemma}\label{lem:asymmetric}
For $d\ge6$, if some $s\ge0$ with $As\le1$ satisfies
\[
 e_d(A)<\min\{e_d^{\rm sym}(A),2s-s^2\},
\]
then no minimizing tensor is symmetric.
\end{lemma}
\begin{proof}
At an optimum over general products all three weights are nonzero by
the bound $|\lambda_j|\ge\min\{1,A\}|c|$ of
\cite[Theorem~1.1]{symmetry}. Suppose that $Z$ is symmetric.
In the first case of Lemma~\ref{lem:power} we can absorb
the signs into the coefficients. This would attain $e_d(A)$
with powers. In the second case $|\lambda|\le\norm Z_F+|\mu|$,
so $\langle T,Z\rangle\le|\lambda|+|\mu|\le\norm Z_F+2$.
As $3-\langle T,Z\rangle\ge0$,
\[
 \mathcal E_A(Z)
 \ge \norm Z_F^2+2s(3-\langle T,Z\rangle)
 \ge \norm Z_F^2+2s(1-\norm Z_F)\ge2s-s^2 .
\]
Both cases contradict the hypotheses. The common rotation and
rescaling preserve symmetry, giving the assertion for every $c\ne0$.
\end{proof}

With $s=10/13$, \eqref{eq:witness} gives $e_d(A)<2s-s^2$
for $d\ge18$. This completes Theorem~\ref{thm:breaking}.

\section{A positive limiting cost for powers}\label{sec:bounded}

Set $\beta=2^{-1/3}$ and $m_\infty=3-3\beta$. For every $d\ge1$,
\begin{equation}\label{eq:close}
 m_\infty-\frac2d\le m_d\le m_\infty<\frac{16}{25}.
\end{equation}
Indeed, let $q=(1+h)/2$ for $h\in[0,1]$. Since
$q^2-h=(1-q)^2$, the difference of powers satisfies
\[
 0\le q^{2d}-h^d\le d(1-q)^2q^{2d-2}\le 1/d.
\]
The last inequality follows by squaring $d(1-q)q^{d-1}\le1$,
which is Bernoulli's inequality at $(1-q)/q$ after dropping
the nonnegative term $q^d$. Put $x=q^{d/2}$. Then
\[
 3-4x+2x^4-m_\infty
 =2(x-\beta)^2\big((x+\beta)^2+2\beta^2\big)\ge0 .
\]
Thus $R_d(h)\ge m_\infty-2/d$. Conversely, taking
$h=\beta^{4/d}$ gives $x\ge\beta$ by the arithmetic-geometric
mean inequality, and hence $R_d(h)\le m_\infty$. Finally
$\beta>79/100$ by cubing, proving \eqref{eq:close}.

\smallhead{Matching the norm and correlation}
By Lemma~\ref{lem:angles} and \eqref{eq:close},
$(10/13)^2<m_{18}\le m_\infty<(4/5)^2$.
Thus Theorem~\ref{thm:bounded} covers $A_d\le5/4$ and also
$A_d\to1/\sqrt{m_\infty}$ from above.
Under its limsup hypothesis, $A_d\sqrt{m_\infty}<B$ eventually for each $B>1$.
Hence $B_d=\max\{1,A_d\sqrt{m_\infty}\}\to1$.
Set $s_d=\sqrt{m_\infty}/B_d$. Then $A_ds_d\le1$ and the lower
bound $2s_d\sqrt{m_d}-s_d^2$ in \eqref{eq:penalty} tends to $m_\infty$.

For the upper bound take powers at $0,\pm\theta$ with weights
$1,-b,-b$, $0\le b\le1$. If $\cos(d\theta)=-1$,
\begin{equation}\label{eq:power-trial}
 e_d^{\rm sym}(A)\le
 1+2b^2-4b\cos^d\theta+2b^2\cos^d(2\theta)+\frac2A(2-2b).
\end{equation}
Take $b=1$, $x=\sqrt{2\log 2/3}$ and
\[
 \theta_d=\frac{\pi}{d}
 \left(2\left\lfloor\frac{x\sqrt d}{2\pi}\right\rfloor+1\right).
\]
Then $\cos(d\theta_d)=-1$ and
$|\sqrt d\,\theta_d-x|\le\pi/\sqrt d$. Since
$1-\cos\theta=2\sin^2(\theta/2)$, we have
$d(\cos\theta_d-1)\to-x^2/2$ and
$\cos^d\theta_d\to e^{-x^2/2}=\beta$.
Likewise $\cos^d(2\theta_d)\to\beta^4$. The right side of
\eqref{eq:power-trial} tends to $3-4\beta+2\beta^4=m_\infty$.
This proves Theorem~\ref{thm:bounded}.

\section{One exceptional slot}\label{sec:slot}

We now allow the factors of each product to vary from slot to slot.
The regime of interest has $\norm{Z}_F$ small and
$\sum_j|b_j|$ appreciably larger than two. Then all three products
are nearly parallel up to sign after deletion of a single slot. The two real
coordinates in that slot will supply the complex vectors in
\eqref{eq:trial}.

\begin{lemma}\label{lem:slot}
Let $0<r\le1/4$, $\norm{Z}_F\le r^6$ and $\sum_j|b_j|\ge2+2r$.
For a set $I$ of slots put
\[
 D_{jk}(I)=\prod_{i\in I}\langle v_{ji},v_{ki}\rangle,\qquad
 \delta_{jk}(I)=1-D_{jk}(I)^2 .
\]
There is a slot $h$ such that $I_h=\{h\}^c$ satisfies
$\delta_{2j}(I_h)<r^2$ for every $j$.
\end{lemma}
\begin{proof}
Write $a_j=|b_j|$, so $2r\le a_j\le1$. First, on the full set of
slots $\Omega$, we have $\delta_{jk}(\Omega)\ge3r^2$ for distinct
$j,k$. Indeed, let $\ell$ be the remaining index and take the inner
product of $Z$ with $b_jP_j+b_kP_k-b_\ell P_\ell$. This gives
\[
 |a_j^2+a_k^2+2b_jb_k D_{jk}(\Omega)-a_\ell^2|\le 3r^6 .
\]
Each triangle inequality for the $a_j$ has slack at least $2r$.
Thus $(a_j+a_k)^2-a_\ell^2$ and $a_\ell^2-(a_j-a_k)^2$ are
both at least $4r^2$. Consequently
$2a_ja_k(1-|D_{jk}(\Omega)|)\ge4r^2-3r^6\ge7r^2/2$.
Squaring the bound $|D_{jk}(\Omega)|\le1-7r^2/4$ proves the claim.

Next split the slots into $I,I^c$ and write $P_j^I$ for the
restricted product. Test $Z$ against
\[
 (P_j^I-D_{jk}(I)P_k^I)\otimes
 (P_j^{I^c}-D_{j\ell}(I^c)P_\ell^{I^c}).
\]
Only term $j$ can contribute. Expanding the test into four unit products
with coefficients of magnitude at most one gives
\[
 a_j\delta_{jk}(I)\delta_{j\ell}(I^c)\le4r^6 .
\]
Hence the two deficits cannot both reach $r^2$.

Choose an inclusion-minimal $I$ with $\delta_{01}(I)\ge r^2$.
Then $\delta_{02}(I^c)<r^2$. For any proper subset $J$ of $I$,
$\delta_{01}(J)<r^2$ implies $\delta_{01}(J^c)\ge r^2$, since
deficits are subadditive on disjoint unions. It follows that
$\delta_{02}(J)<r^2$. If $I$ split into two nonempty parts,
their deficits together with that of $I^c$ would give
$\delta_{02}(\Omega)<3r^2$. Figure~\ref{fig:slot} shows this
contradiction. Thus $I=\{h\}$, and the test with $j=1,k=0$
also gives $\delta_{12}(I^c)<r^2$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\node[mute,anchor=east] at (-.25,1.9) {pair $0,1$};
\node[mute,anchor=east] at (-.25,0) {pair $0,2$};
\draw[fill=mist] (0,1.56) rectangle (6,2.24);
\draw[dashed] (6,1.56) rectangle (9,2.24);
\node at (3,1.9) {$I$ minimal with $\delta_{01}(I)\ge r^2$};
\node at (7.5,1.9) {$I^c$};
\foreach \x/\tag in {1.5/J,4.5/{I\setminus J},7.5/{I^c}}{
\draw[fill=faint] (\x-1.5,-.35) rectangle (\x+1.5,.35);
\node at (\x,0) {$\delta_{02}(\tag)<r^2$};
\draw[flowarrow] (\x,1.56) -- (\x,.35);}
\node[fill=white] at (3,.95) {proper parts};
\node[fill=white] at (7.5,.95) {cut test};
\end{tikzpicture}
\caption{Why a minimal set is a singleton. In a hypothetical split into
two nonempty parts, each arrow applies the cut test, using minimality
on the left. The three lower boxes cover all slots, yet their sum
falls below the required full deficit $3r^2$.}\label{fig:slot}
\end{figure}

\begin{lemma}\label{lem:trial}
Under the assumptions of Lemma~\ref{lem:slot} there is a choice in
\eqref{eq:trial} with
\[
 V^2\le d\norm{Z}_F^2,\qquad \langle T_d(1),Z\rangle\le S+28r^2 .
\]
\end{lemma}
\begin{proof}
Identify each factor with its unit complex coordinate. For $i\in I_h$
write $\overline{v_{2i}}v_{ji}=\alpha_{ji}(1+\ii q_{ji})$ with
$\alpha_{ji},q_{ji}$ real. This is possible because the product of
the real parts, $D_{2j}(I_h)$, is nonzero. Set
\[
 z_j=b_jD_{2j}(I_h)\overline{v_{2h}}v_{jh},\qquad
 t_j=\sum_{i\in I_h} q_{ji},\qquad t_2=0 .
\]
In the product basis with first direction $v_{2i}$ and second
direction $\ii v_{2i}$, group coordinates into complex pairs at $h$.
The pair using the second direction precisely on $J\subseteq I_h$
outside $h$ is $\sum_j z_j\prod_{i\in J}q_{ji}$. The empty set and
the singletons therefore give
\begin{equation}\label{eq:projections}
 \left|\sum_jz_j\right|\le\norm{Z}_F,\qquad
 \left|\sum_jz_j t_j\right|^2\le
 d\sum_{i\in I_h}\left|\sum_jz_jq_{ji}\right|^2\le d\norm{Z}_F^2 .
\end{equation}
For a single slot,
$|\alpha(1+\ii q)-\alpha e^{\ii q}|\le8(1-|\alpha|)$.
For $|\alpha|<3/4$ use the triangle inequality. Otherwise $|q|\le1$
and $|e^{\ii q}-1-\ii q|\le q^2$ with
$|\alpha|q^2=(1-\alpha^2)/|\alpha|$. A telescoping product gives
error at most $8(1-|D_{2j}(I_h)|)\le8r^2$ for term $j$, since each
preceding replacement contributes a factor $|\alpha|$ to the next
error. Removing the common unit phase $\prod_i v_{2i}$ now yields
\[
 \langle T_d(1),Z\rangle\le\left|\sum_j z_je^{\ii t_j}\right|+24r^2.
\]
Take $x=z_0/(1+r^6)$, $y=z_1/(1+r^6)$ and $u=t_0,v=t_1$.
By \eqref{eq:projections}, $|z_0+z_1|\le1+r^6$, so this is feasible
and the bound on $V$ holds. Replacing $z_2$ by $-z_0-z_1$ costs at
most $r^6$. The resulting modulus is $(1+r^6)S$ and $S\le3$.
\end{proof}

\section{Passing to the triangle problem}\label{sec:limit}

\smallhead{Realizing a triangle}
We now reverse the construction and realize each fixed triangle
by three products. For a choice in \eqref{eq:trial} put
$(z_0,z_1,z_2)=(x,y,-x-y)$ and $(t_0,t_1,t_2)=(u,v,0)$.
In order $d=n+1$ use the real coefficient $|z_j|$, the weighted first
factor $\lambda z_j$ and $n$ further factors $e^{\ii t_j/n}$.
Choose a common phase $|\lambda|=1$ to attain correlation $S$.
If $z_j=0$ the first unit direction is arbitrary.
Since $\sum_jz_j=0$, the squared norm is
\[
 \norm{Z}_F^2=-2\sum_{j<\ell}\Real(z_j\overline{z_\ell})
 \left(1-\cos^n((t_j-t_\ell)/n)\right).
\]
For fixed $w$, write $c_n=\cos(w/n)$. Then
$n^2(1-c_n)\to w^2/2$ by the half-angle identity. For large $n$
the geometric sum and Bernoulli's inequality give
\[
 n(1-c_n)(1-n(1-c_n))\le 1-c_n^n\le n(1-c_n).
\]
Thus
$d\norm{Z}_F^2\to-\sum_{j<\ell}\Real(z_j\overline{z_\ell})
(t_j-t_\ell)^2=V^2$.

\smallhead{A uniform lower bound}
Compare the penalty coefficient $2d/A$ with a fixed $\gamma\ge0$.
Suppose $B\le\gamma$ and $B\le V^2+\gamma(3-S)$ for every feasible
choice. For $0<r\le1/4$ we claim
\begin{equation}\label{eq:uniform}
 B\le d r^{12},\quad \gamma-r\le2d/A
 \quad\Longrightarrow\quad
 d\,e_d(A)\ge B-(28\gamma+6)r .
\end{equation}
Indeed, the squared norm alone suffices if $\norm{Z}_F>r^6$.
Otherwise replacing $2d/A$ by $\gamma$ in the penalty can increase
the scaled cost by at most $6r$. If $\sum_j|b_j|\le2+2r$,
the new penalty is at least $\gamma(1-2r)\ge B-2\gamma r$.
For larger coefficient mass apply Lemma~\ref{lem:trial} to obtain
a lower bound $B-28\gamma r^2$ for the new cost.

\smallhead{Linear caps}
At $x=y=1/2$ and $(u,v)=(\pi,-\pi)$ one has $V=0$ and $S=2$.
Thus $H(a)\le2/a$. When $A_d/d\to a>0$, apply \eqref{eq:uniform}
with $B=H(a)$ and $\gamma=2/a$ for each fixed $r$, then let $r\downarrow0$.
The construction above bounds the upper limit by the cost of every
triangle, which proves convergence to $H(a)$.

\section{The critical ratio and the sublinear limit}\label{sec:critical}

Write $T_0=2\pi/3$ in this section. We will prove the sharp inequality
\begin{equation}\label{eq:sharp}
  2(S-2)\le a_* V^2 .
\end{equation}
To see the source of the constant, take
$x=e^{-\ii\pi/3}$, $y=e^{\ii\pi/3}$ and angles $-t,t,0$.
For $0\le t\le T_0$,
\begin{equation}\label{eq:equilateral}
 V^2=3t^2,\qquad S=1-\cos t+\sqrt3\sin t=1+2\cos(t-T_0).
\end{equation}
The maximum in \eqref{eq:critical} exists by compactness. Testing
$t=\pi/2$ gives $a_*>4/21$. Substituting a maximizer of
\eqref{eq:critical} into \eqref{eq:equilateral} gives equality in
\eqref{eq:sharp} with $V>0$.

\subsection{Two bounds for the correlation}

Keep the angles in \eqref{eq:trial} real, since reducing them
individually modulo $2\pi$ can change $V$. Order them and subtract
the middle one. We now use $u,v$ for the nonnegative gaps on its
two sides, so the shifted angles are $-u,0,v$. For the corresponding
outer vectors $X,Y$ we have $V=|vY-uX|$. Put
\[
 t=(u+v)/2,\quad s=(u-v)/2,\quad C=\cos t,\quad \kappa=\sin t/t .
\]
We may take $t>0$ since $S=0$ at $t=0$. Multiplication by
$e^{\ii s}$ gives
\begin{align*}
 S&=|Xe^{-\ii t}+Ye^{\ii t}-(X+Y)e^{\ii s}|\\
  &=|(X+Y)(C+\ii \kappa s-e^{\ii s})+\ii \kappa(vY-uX)|.
\end{align*}
It follows that
\begin{equation}\label{eq:line}
 S\le 1-C+\kappa V\quad(0<t\le\pi),\qquad
 S\le 2-uv\kappa^2/2+|\kappa|V\quad(t>0).
\end{equation}
For the first bound, concavity of sine gives
$\kappa|s|\le\sin|s|$ for $|s|\le t\le\pi$. Also $\kappa^2\ge C$, since
$\tan(t/2)\ge t/2$ implies $\kappa\ge(1+C)/2$ for $t<\pi$ and the
endpoint follows directly. Using $2(1-\cos s)\le s^2$ when $C>0$,
we obtain
\[
 |C+\ii \kappa s-e^{\ii s}|^2-(1-C)^2
   =2C(1-\cos s)+\kappa^2s^2-2\kappa s\sin s\le0 .
\]
For the second use $|C+\ii \kappa s|^2=1-uv\kappa^2$.

The next bound is independent of $V$. For $\pi/3\le t\le T_0$,
\begin{equation}\label{eq:steiner}
 S\le 1-C+\sqrt3\sin t .
\end{equation}
To prove it, subtract a common point $W$ from the three unit complex
numbers in the first formula for $S$. Since $|X|,|Y|,|X+Y|\le1$,
the sum of their distances to $W$ bounds $S$. We choose $W$ on a
segment ending at the middle point $B=e^{\ii s}$, as in
Figure~\ref{fig:three-distances}. Compare the Fermat--Torricelli
construction \cite[Theorems~1 and~2]{oprea}. The calculation
below also covers degenerate triangles.

Let $\alpha=\sin t/\sqrt3$, $q=C-3\alpha$, $D=|B-q|$ and
$l+\ii m=(B-q)/D$. We have $\alpha\ge C$ and $q<0$ since
$|C|\le1/2$. Also $l\ge\sqrt3|m|$, by expanding
$\cos(|s|+\pi/3)\ge\cos(t+\pi/3)$. The identity
\[
 D^2-4\alpha l D=2(\cos s-C)(\alpha-C)\ge0
\]
places $W=q+4\alpha l(l+\ii m)$ on $[q,B]$. Direct squaring, using
$l^2+m^2=1$, gives
\[
 |e^{\pm\ii t}-W|=2\alpha(l\mp\sqrt3 m).
\]
These lengths add up to $4\alpha l=|W-q|$. Including $|B-W|$
gives $D\le1-q$ and proves \eqref{eq:steiner}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart,x=2.1cm,y=2.1cm]
\coordinate (Q) at (-1.73205,0);
\coordinate (U) at (0,1);
\coordinate (L) at (0,-1);
\coordinate (M) at (.866025,.5);
\coordinate (W) at (.494872,.428571);
\draw[black!50] (0,0) circle[radius=1];
\draw[densely dashed,black!70] (U)--(Q)--(L)--cycle;
\draw[line width=.95pt] (U)--(W)--(L) (W)--(M);
\draw[black!70,line width=.75pt] (Q)--(W);
\foreach \p in {Q,U,L,M,W}{\fill (\p) circle[radius=1.55pt];}
\node[left] at (Q) {$q$};
\node[above] at (U) {$e^{\ii t}$};
\node[below] at (L) {$e^{-\ii t}$};
\node[anchor=west] at (M) {$B=e^{\ii s}$};
\node[anchor=north west] at (W) {$W$};
\node[above=3pt] at ($(Q)!.46!(W)$) {$4\alpha l$};
\node[anchor=west,align=left] at (1.34,-.12)
{$|e^{\ii t}-W|+|e^{-\ii t}-W|$\\[2pt]
$\displaystyle\quad=|W-q|$\\[7pt]
$|W-q|+|B-W|=D$};
\end{tikzpicture}
\caption{The three distances for $\pi/3\le t\le 2\pi/3$.
The dashed triangle locates $q$ in this illustration. The two
lengths from $W$ to its upper and lower vertices add to the length
of the gray segment from $q$ to $W$. The three bold segments
therefore have total length $D$.}\label{fig:three-distances}
\end{figure}

\subsection{Proof of the sharp inequality}

For $t\le\pi/3$ the two chords from the middle angle give
$S\le 2\sin(u/2)+2\sin(v/2)\le4\sin(t/2)\le2$.
For $\pi/3\le t\le\pi$, put $p=\sqrt3t$ and $M=1+C$.

\smallhead{The range $t\le T_0$ and $\kappa p\le2M$}
Equations \eqref{eq:line} and \eqref{eq:steiner} give
$S-2\le\min(\kappa V-M,\kappa p-M)$. Also $2(\kappa p-M)\le a_*p^2$ by
\eqref{eq:critical}. This suffices for $V\ge p$. For $V\le p$ use
\[
 (\kappa p-M)V^2-(\kappa V-M)p^2
  =(p-V)\bigl(M(p+V)-\kappa pV\bigr)\ge0 .
\]

\smallhead{The remaining range up to $\pi$}
There is a $b\in[\pi/3,\min(t,T_0)]$ with
$\sqrt3\sin b=2(1+\cos b)$, by continuity and the signs at
$\pi/3$ and $\min(t,T_0)$. Squaring gives
$3(1-\cos b)=4(1+\cos b)$, so \eqref{eq:critical} gives
$1-\cos b\le2a_*b^2$. Concavity of sine on the half angles extends
this to $1-C\le2a_*t^2$. Hence $\kappa^2\le2Ma_*$. The first bound
in \eqref{eq:line} and $(\kappa V-2M)^2\ge0$ yield \eqref{eq:sharp}
when $M>0$. At $M=0$ we have $\kappa=0$.

\smallhead{The range $t>\pi$}
If $uv\ge21/4$, completing the square in the second bound of
\eqref{eq:line} gives $2(S-2)\le V^2/(uv)\le4V^2/21$.
Otherwise $u+v>2\pi$ forces the smaller of $u,v$ to be less
than one and the larger to exceed five. Indeed, if both were at
least one, $uv\ge u+v-1>21/4$. Let $\beta$ be the modulus of
the vector at the larger angle in absolute value. The chord at
the smaller has length at most one, so $S\le1+2\beta$, while
$V\ge5\beta-1$. For $\beta\le1/2$ this suffices. Otherwise
$(5\beta-4)^2\ge0$ gives $2(S-2)\le(2/15)V^2$.

This proves \eqref{eq:sharp}. A trial beats $2/a$ precisely when
$aV^2<2(S-2)$. The equality example and $H(a)\le2/a$ therefore
give the two regimes in Theorem~\ref{thm:critical}.

\smallhead{Certifying the decimals}
By \eqref{eq:equilateral}, the quotient in \eqref{eq:critical}
is $(4\cos(t-T_0)-2)/(3t^2)$. Let $q_0=0.4950925$ and $b=T_0-q_0$.
Use the first nine nonzero Maclaurin terms for each of $\cos q_0$
and $\sin q_0$, bounding the error by the first omitted term,
together with a twenty-decimal enclosure of $\pi$. This gives strict lower
bounds for $\cos q_0,\sin q_0,b$, respectively,
\[
 0.8799247656439081895,\quad
 0.4751130463442497910,\quad
 1.5993026023931954923 ,
\]
with upper bounds obtained by adding $10^{-19}$ to each. The
ratio at $b$ exceeds the lower endpoint in \eqref{eq:critical}.
For the upper endpoint $U$, use the tangent
$\cos(t-T_0)\le\cos q_0+\sin q_0(t-b)$. Writing $c_+,s_+$ for the
upper trigonometric bounds and $s_-,b_-$ for the lower sine and
angle bounds, direct rational arithmetic gives
\[
 4c_+-4s_-b_- -2+\frac{4s_+^2}{3U}<0 .
\]
Thus $4\cos(t-T_0)-2<3Ut^2$ by completing the square.

\subsection{Sublinear caps}

At $t=T_0$ the choice \eqref{eq:equilateral} has $S=3$ and
$V^2=4\pi^2/3$. The construction of Section~\ref{sec:limit}
attains correlation three exactly, so it gives the required upper
limit for every positive cap sequence, even one tending to zero.

For the reverse bound fix $0<L<\sqrt3 T_0$. We claim that $S$ is
uniformly bounded away from three whenever $V\le L$. For
$t\le\pi/3$ we have $S\le2$. For $t>\pi$ use
$|\sin t|\le\min(1,t-\pi)$ to get $|\kappa|\le1/(\pi+1)$.
Hence $S\le2+L/(\pi+1)<3$ by \eqref{eq:line}.
On the compact interval $[\pi/3,\pi]$ an upper bound is
\[
 \min\left(1+2\cos(t-T_0),\,1-\cos t+\frac{\sin t}{t}L\right).
\]
By \eqref{eq:line} the second entry bounds $S$ throughout, and
\eqref{eq:steiner} gives the first bound up to $T_0$.
For $T_0<t\le\pi$ the second is no larger than the first since
$L<\sqrt3t$ and $\sin t\ge0$. At $t=\pi$ both equal two.
The first entry is strictly below three except at $T_0$, where the
second is strictly below three. The maximum is thus less than three.

Take $M<3$ bounding $S$ whenever $V\le L$ and set
$B=L^2$, $\gamma=\max(B,B/(3-M))$. Then $V^2+\gamma(3-S)\ge B$ for
every trial, by splitting at $V=L$. As $A_d/d\to0$, the hypotheses
of \eqref{eq:uniform} hold eventually for every fixed $r$ in its
range. Let $r\downarrow0$ and then $L\uparrow\sqrt3 T_0$. This
proves the sublinear assertion of Theorem~\ref{thm:critical}.

\section{The cost of powers and the first return}\label{sec:return}

\subsection{Powers at a linear cap}

We now use Lemma~\ref{lem:slot} to show why powers behave
differently from general products. For $d\ge2$ and $0<r\le1/4$,
a sum of three powers with $|b_j|\le1$ satisfies
\begin{equation}\label{eq:mass}
 \norm Z_F\le r^6\quad\Longrightarrow\quad
 \sum_j|b_j|<2+2r.
\end{equation}
Indeed, if the sum of the magnitudes reached $2+2r$, that lemma
would give a slot $h$ with $\delta_{20}(\{h\}^c)<r^2$.
For powers, the local inner product is the same in every slot.
As $d-1\ge1$, we have
$\delta_{20}(\{h\})\le\delta_{20}(\{h\}^c)$. Subadditivity then
gives $\delta_{20}(\Omega)<2r^2$, contradicting the full deficit
bound $3r^2$ in the proof of the lemma. Hence
\[
 e_d^{\rm sym}(A)\le r^{12}
 \quad\Longrightarrow\quad
 A e_d^{\rm sym}(A)\ge2(1-2r)
\]
by the correlation penalty.

For $A_d/d\to a>0$, take $b=1/2$, $\theta=\pi/d$ in
\eqref{eq:power-trial}. Then
\[
 e_d^{\rm sym}(A_d)\le
 2(1-\cos^d(\pi/d))-\tfrac12(1-\cos^d(2\pi/d))+\frac2{A_d}.
\]
Upon multiplication by $d$, the first two limits cancel by
Section~\ref{sec:limit}. This gives an upper limit of at most
$2/a$. In particular $e_d^{\rm sym}(A_d)\to0$, so the preceding
lower bound applies eventually for each fixed $r$. Letting
$r\downarrow0$ gives the limit $2/a$. This completes
Theorem~\ref{thm:critical}. In particular,
\begin{equation}\label{eq:lead-diff}
 d\big(e_d^{\rm sym}(A_d)-e_d(A_d)\big)
 \longrightarrow 2/a-H(a),
\end{equation}
which is positive exactly for $0<a<a_*$.

\subsection{Uniform strictness below the critical ratio}

We prove Corollary~\ref{cor:return}. Both minima are continuous
in $A>0$ by compactness of the fixed parameter spaces in
\eqref{eq:cost}. The equality set in \eqref{eq:first} is nonempty
by the large-cap result of \cite[Theorem~1.2]{symmetry}. By
Theorem~\ref{thm:breaking} it lies above $13/10$, so its infimum
is positive and belongs to the set.

Now fix $0<a<a_*$. Choose a trial in \eqref{eq:trial} and
$0<r\le1/4$ such that
\[
 aV^2+2(3-S)<2(1-2r).
\]
This is possible since $H(a)<2/a$. Realize the trial as in
Section~\ref{sec:limit}, obtaining sums $Z_d$ with correlation
$S$ and $d\norm{Z_d}_F^2\to V^2$. For all sufficiently large
$d$, uniformly over $0<A\le ad$,
\begin{equation}\label{eq:strict}
 A e_d(A)\le ad\norm{Z_d}_F^2+2(3-S)<2(1-2r),
 \qquad e_d(A)<r^{12}.
\end{equation}
For the second inequality use a separate trial. Taking
$x=2\pi/3$ in \eqref{eq:ray} gives the bound
$3-2\cos^n(x/n)-\cos^n(2x/n)$, which tends to zero
independently of $A$.

By \eqref{eq:mass} and its consequence, \eqref{eq:strict} rules
out equality. Hence $A_{\rm first}(d)>ad$.

\begin{samepage}
Finally take $s=\min(r,1/A)$ in Lemma~\ref{lem:asymmetric}.
If $s=r$, the bound $e_d(A)<r^{12}$ gives $e_d(A)<2s-s^2$.
If $s=1/A$, then $A(2s-s^2)=2-1/A\ge2-r$ and the first
inequality in \eqref{eq:strict} suffices. This excludes every
symmetric optimal tensor throughout the interval.
\end{samepage}

\smallhead{Formalization and assistance}
The distribution at
\href{https://github.com/ixixi/flattening-border-rank/tree/v1.2.1}{%
\texttt{ixixi/flattening-border-rank}, tag \texttt{v1.2.1}},
contains this paper, the matching statement index
\texttt{FORMALIZATION.md} and checks in \texttt{checks/Verify.lean}.
The \href{https://github.com/ixixi/flattening-border-rank/tree/827d6e6cb16712d6fda4d5f9957e68de27e23f2f/FlatteningBorderRank}{%
Lean source at commit \texttt{827d6e6cb167}} uses the conventions of \cite{sim}.

AI systems contributed to proofs, literature searches, formalization,
writing, diagrams and typesetting. An AI-generated note supplied the three-term
construction, the obstruction for powers and a proposed asymptotic
analysis. The proofs here sharpen the finite estimates and use a
different reduction to the triangle problem and a three-distance
bound for the critical ratio. AI feedback helped distinguish optimal
tensors from their representations and suggested including the
endpoint in Theorem~\ref{thm:bounded}.

\end{document}